\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Ordered graphs with bounded saturation function and unbounded cyclic saturation function},
  pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{problem}[theorem]{Problem}

\newcommand{\satl}{\mathrm{sat}_{<}}
\newcommand{\satc}{\mathrm{sat}_{\circlearrowright}}
\newcommand{\file}[1]{\texttt{#1}}

\newcommand{\hf}{0.2}
\newcommand{\arch}[4][]{\draw[#1] (#2,0) .. controls (#2,{\hf*(#3-#2)}) and (#3,{\hf*(#3-#2)}) .. (#3,0)
  node[pos=0.5,above,inner sep=1.5pt] {\scriptsize #4};}

\title[Bounded saturation and unbounded cyclic saturation]{Ordered graphs with bounded saturation function\\
and unbounded cyclic saturation function}
\author{Dylan Ireland}
\date{December 2026}
\subjclass[2020]{05C35, 05C70}
\keywords{saturation, ordered graph, cyclically ordered graph, ordered matching}

\begin{document}

\begin{abstract}
An ordered graph $H$ saturates an ordered graph $G$ if $H$ does not contain $G$, but every new edge creates a copy of $G$.
Let $\mathrm{sat}_<(n,G)$ be the least number of edges of such a graph $H$ with $n$ vertices, and let
$\mathrm{sat}_\circlearrowright(n,G)$ be the same number for the cyclic order of the vertices. Bo\v skovi\'c and Keszegh
proved that each of these functions is either bounded or of order $n$, and they asked whether
$\mathrm{sat}_\circlearrowright(n,G)=O(\mathrm{sat}_<(n,G))$ for every ordered graph $G$. The answer is no. For a matching
$G$ with $7$ edges we show that $\mathrm{sat}_<(n,G)\le435$ for all $n\ge31$, while
$\mathrm{sat}_\circlearrowright(n,G)\ge n/2$ for all $n\ge3$. The upper bound comes from an explicit graph with $31$
vertices and $16$ edges that can be checked by hand. The lower bound is a case of a general statement: the cyclic saturation
function is linear if the circle can be divided into arcs without edges between them such that every arc is contained in the
rest. The construction gives infinitely many such graphs $G$.
\end{abstract}

\maketitle

\section{Introduction}

\subsection*{Ordered graphs and saturation}

An \emph{ordered graph} is a finite simple graph whose vertices are linearly ordered. We number the vertices
$1,2,3,\dots$ from left to right and write, for example, 2-5 for the edge that joins the vertices $2$ and $5$. A
\emph{cyclically ordered graph} is a finite simple graph whose vertices lie on a circle, and we go through them clockwise.
Let $G$ and $H$ be two graphs of the same kind. We say that $H$ \emph{contains} $G$ if there is an injective map from the
vertices of $G$ to the vertices of $H$ that respects the order and maps edges to edges. The images of the vertices and edges
of $G$ form a \emph{copy} of $G$ in $H$. There may be more edges of $H$ between the vertices of a copy. The graph $H$
\emph{saturates} $G$ if $H$ does not contain $G$, but every new edge creates a copy of $G$: for any two vertices $x$ and $y$
that are not adjacent in $H$, the graph $H+xy$ contains $G$.

Let $G$ be an ordered graph with at least one edge. By $\satl(n,G)$ we denote the least number of edges of an ordered graph
with $n$ vertices that saturates $G$. Such graphs exist: begin without edges, and add edges as long as no copy of $G$ arises.
The \emph{cyclic closure} of $G$ is the cyclically ordered graph in which the first vertex of $G$ follows the last one. By
$\satc(n,G)$ we denote the least number of edges of a cyclically ordered graph with $n$ vertices that saturates the cyclic
closure of $G$.

For example, let $G$ be the matching 1-2, 3-4, and let $n=4$, see Figure~\ref{fig:small}. In the linear order the only copy of
$G$ on four vertices consists of the edges 1-2 and 3-4. So a graph that saturates $G$ has all six edges except one of these
two, and $\satl(4,G)=5$. In the cyclic order the edges 2-3 and 1-4 form a copy of $G$ as well. Now one edge of each of the
two pairs is missing, and $\satc(4,G)=4$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\renewcommand{\hf}{0.7}
\arch[thick]{1}{2}{}
\arch[thick]{3}{4}{}
\foreach \i in {1,...,4} {\fill (\i,0) circle[radius=1.6pt]; \node[below,inner sep=4pt] at (\i,0) {\scriptsize \i};}
\begin{scope}[shift={(8,0.2)}]
\draw[dotted] (0,0) circle[radius=0.7];
\coordinate (p1) at (135:0.7);
\coordinate (p2) at (45:0.7);
\coordinate (p3) at (-45:0.7);
\coordinate (p4) at (-135:0.7);
\draw[thick] (p1) -- (p2) (p3) -- (p4);
\draw[dashed] (p2) -- (p3) (p4) -- (p1);
\foreach \i in {1,...,4} \fill (p\i) circle[radius=1.6pt];
\node at (135:0.95) {\scriptsize 1};
\node at (45:0.95) {\scriptsize 2};
\node at (-45:0.95) {\scriptsize 3};
\node at (-135:0.95) {\scriptsize 4};
\end{scope}
\end{tikzpicture}
\caption{The matching 1-2, 3-4 and its cyclic closure. On the circle the two dashed edges form a second copy.}
\label{fig:small}
\end{figure}

\subsection*{The question}

Bo\v skovi\'c and Keszegh \cite{BK} introduced the functions $\satl$ and $\satc$. They proved that for every $G$ each of them
is either bounded or of order $n$ \cite[Theorems 3 and 30]{BK}. For graphs without an order the same was shown by
K\'aszonyi and Tuza \cite{KT}, and there the function is bounded if and only if $G$ has an isolated edge. For ordered graphs
no such description is known, not even for matchings \cite[Section 1.1]{BK26}. Here a \emph{matching} is a graph in which every
vertex has degree one. Bo\v skovi\'c and Keszegh also compared the two orders \cite[Section 5]{BK}. They have graphs $G$ for
which both functions are bounded, such as 1-3, 2-7, 4-5, 6-8, graphs for which both are linear, such as 1-3, 2-4, and graphs for
which only $\satc(n,G)$ is bounded, such as 1-5, 2-6, 3-4. They had no example of the fourth case, in which $\satl(n,G)$ is
bounded and $\satc(n,G)$ is linear, and they asked the following question.

\begin{problem}[{\cite[Problem 42]{BK}}]\label{prob:main}
Is it true for every ordered graph $G$ that $\satc(n,G)=O(\satl(n,G))$?
\end{problem}

\subsection*{Results}

The answer is no.

\begin{theorem}\label{thm:main}
Let $G$ be the matching with the vertices $1,2,\dots,14$ and the edges
\begin{center}
1-3,\quad 2-13,\quad 12-14,\quad 4-6,\quad 5-8,\quad 7-9,\quad 10-11.
\end{center}
Then $\satl(n,G)\le435$ for all $n\ge31$, and $\satc(n,G)\ge n/2$ for all $n\ge3$.
\end{theorem}

Figure~\ref{fig:G} shows this matching. The lower bound for the cyclic order follows from a general statement with a short
proof, Theorem~\ref{thm:blocks} in Section~\ref{sec:cyclic}. For the upper bound we describe in Section~\ref{sec:linear} an
ordered graph with $31$ vertices and $16$ edges. One of its vertices is isolated, the graph does not contain $G$, and every new
edge at the isolated vertex creates a copy of $G$. All of this can be checked by hand. In Section~\ref{sec:family} we see that
the same construction works for infinitely many matchings.

\begin{theorem}\label{thm:family}
For $k\ge1$ let $G_k$ be the matching with $12+2k$ vertices and $6+k$ edges that we get from the matching $G=G_1$ of
Theorem~\ref{thm:main} if we put $k$ edges side by side in the place of the edge 10-11. Then
$\satl(n,G_k)\le\binom{24+6k}2$ for all $n\ge25+6k$, and $\satc(n,G_k)\ge n/2$ for all $n\ge3$.
\end{theorem}

Bo\v skovi\'c and Keszegh also name one matching for which $\satl$ is bounded and the answer in the cyclic order was not known
\cite[Theorem 20 and Section 5]{BK}. It is 1-5, 2-3, 4-9, 6-7, 8-10, the linked matching $\Gamma_{\{1,1,0\}}$ in their notation.
Public notes of 22 December 2026 \cite{Circle} settle this case: $\satc(n,\Gamma_{\{1,1,0\}})\le31$ for all $n\ge11$. The notes also
contain two infinite families of linked matchings for which $\satc$ is bounded, and they leave Problem~\ref{prob:main} open.

\subsection*{Several forbidden graphs}

The \emph{rotations} of $G$ are the ordered graphs that we get if we cut its cyclic closure open between two neighboring
vertices. As noted in \cite[Section 5]{BK}, $\satc(n,G)$ is also the least number of edges of an ordered graph with $n$ vertices
that contains no rotation of $G$ and in which every new edge creates a copy of one of them. So by Theorem~\ref{thm:main} a
bounded saturation function can become linear if we forbid all rotations of a graph and not only the graph itself.
Bo\v skovi\'c and Keszegh also asked whether forbidding two graphs $A$ and $B$ always gives a function of at most the order of
$\satl(n,A)$ \cite[Problem 43]{BK}. A public note of 18 December 2026 \cite{Note} answers this in the negative: for the
matchings 1-3, 2-7, 4-5, 6-8 and 1-2, 3-4, 5-6, 7-8 the function of the first one is bounded, and that of the pair is at least
$n-1$ for $n\ge8$.

\section{Cyclic orders: a condition for linear growth}\label{sec:cyclic}

For ordered graphs $B_1,\dots,B_r$ let $B_1B_2\cdots B_r$ be the ordered graph that consists of a copy of $B_1$, to the right of
it a copy of $B_2$, and so on, without edges between different copies. We call $B_1,\dots,B_r$ the \emph{blocks}. The graphs
$B_1B_2\cdots B_r$ and $B_2\cdots B_rB_1$ have the same cyclic closure.

\begin{theorem}\label{thm:blocks}
Let $r\ge2$, and let $B_1,\dots,B_r$ be ordered graphs with at least one edge each. Suppose that for every $i$ the graph
$B_{i+1}\cdots B_rB_1\cdots B_{i-1}$, which consists of the other blocks, contains $B_i$. Let $C$ be the cyclic closure of
$B_1B_2\cdots B_r$. If a cyclically ordered graph $H$ with $n\ge3$ vertices saturates $C$, then $H$ has no isolated vertex.
Hence $\satc(n,B_1B_2\cdots B_r)\ge n/2$ for all $n\ge3$.
\end{theorem}

\begin{proof}
Suppose that $u$ is an isolated vertex of $H$. Let $1,2,\dots,n-1$ be the other vertices in clockwise order, beginning after
$u$. For every $x\in\{1,\dots,n-1\}$ we choose a copy of $C$ in $H+ux$. It contains the edge $ux$, because $H$ does not contain
$C$. This edge belongs to the copy of one of the blocks, say $B_i$. The vertices of this block lie on an arc of the circle that
contains $u$ and $x$ and no vertex of the other blocks. So the other blocks lie on the rest of the circle, clockwise in the
order $B_{i+1},\dots,B_r,B_1,\dots,B_{i-1}$. The rest of the circle is an arc without $u$ and $x$. Hence the vertices of the
other blocks are either all in $\{x+1,\dots,n-1\}$ or all in $\{1,\dots,x-1\}$. In the first case we say that $x$ has type $R$,
in the second case that $x$ has type $L$.

There is at least one other block. Therefore $x=1$ has type $R$ and $x=n-1$ has type $L$, since the other set is empty. So
there is an $x$ with $1\le x\le n-2$ such that $x$ has type $R$ and $x+1$ has type $L$. In the copies of $C$ that we have chosen
for $x$ and for $x+1$ let $ux$ belong to $B_i$ and $u(x+1)$ to $B_j$. The other blocks of these two copies do not contain $u$, so
their edges are edges of $H$. We see that $H$ contains
\begin{align*}
&B_{j+1}\cdots B_rB_1\cdots B_{j-1}\quad\text{on the vertices }1,\dots,x,\text{ and}\\
&B_{i+1}\cdots B_rB_1\cdots B_{i-1}\quad\text{on the vertices }x+1,\dots,n-1 .
\end{align*}
The second graph contains $B_j$: if $i\ne j$, then $B_j$ is one of its blocks, and if $i=j$, this is our assumption. So $H$
contains $B_{j+1}\cdots B_rB_1\cdots B_{j-1}$ on the vertices $1,\dots,x$ and $B_j$ on the vertices $x+1,\dots,n-1$. Together
they form a copy of $C$ in $H$, a contradiction. Thus every vertex of $H$ has degree at least one, and $H$ has at least $n/2$
edges.
\end{proof}

\subsection*{Which graphs are covered}

The assumption holds in particular if every block is contained in one of the other blocks. So $\satc(n,BB)$ is linear for every
ordered graph $B$ with at least one edge, and so is $\satc(n,BB\cdots B)$ with more than two blocks $B$. Let $m$ be the ordered
graph with two vertices and one edge. For $B=m$ we get the matchings $mm\cdots m$, for which Bo\v skovi\'c and Keszegh proved
linear growth in another way \cite[Claim 37]{BK}. For $mm$ O'Neill and Spiro found the exact value $n$ \cite[Theorem 1.1]{OS}.
Since $m$ is contained in every graph with an edge, we may also add blocks $m$, as in $BBm$.

A \emph{minedge} of a cyclically ordered graph is an edge whose two ends are neighbors on the circle and have degree one.
Bo\v skovi\'c and Keszegh have two other conditions for linear growth: the graph has no minedge \cite[Claim 34]{BK}, or it
contains $mmm$ and every edge that is not a minedge has another edge on either side of it \cite[Theorem 38]{BK}. The matching in
Theorem~\ref{thm:main} satisfies neither of them, since 10-11 is a minedge, and on one side of the edge 1-3 there is only the
vertex $2$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.56cm,y=1cm]
\renewcommand{\hf}{0.24}
\arch[thick]{1}{3}{}
\arch[thick]{2}{13}{}
\arch[thick]{12}{14}{}
\arch{4}{6}{}
\arch{5}{8}{}
\arch{7}{9}{}
\arch{10}{11}{}
\foreach \i in {1,...,14} {\fill (\i,0) circle[radius=1.4pt]; \node[below,inner sep=4pt] at (\i,0) {\scriptsize \i};}
\begin{scope}[shift={(20.5,0.75)},x=1cm,y=1cm]
\foreach \i in {1,...,14} \coordinate (v\i) at ({90-(\i-1)*360/14}:1.5);
\draw[thick] (v1) -- (v3) (v2) -- (v13) (v12) -- (v14);
\draw (v4) -- (v6) (v5) -- (v8) (v7) -- (v9) (v10) -- (v11);
\foreach \i in {3.5,9.5,11.5} \draw[dotted,thick] ({90-(\i-1)*360/14}:1.2) -- ({90-(\i-1)*360/14}:2);
\foreach \i in {1,...,14} {\fill (v\i) circle[radius=1.4pt]; \node at ({90-(\i-1)*360/14}:1.78) {\scriptsize \i};}
\end{scope}
\end{tikzpicture}
\caption{The matching $G$ of Theorem~\ref{thm:main} and its cyclic closure. The dotted lines separate the blocks: two copies of
$\Gamma_3$ on the vertices 12, 13, 14, 1, 2, 3 and 4 to 9, and $m$ on 10, 11.}
\label{fig:G}
\end{figure}

\subsection*{The lower bound in Theorem~\ref{thm:main}}

Let $\Gamma_3$ be the matching 1-3, 2-5, 4-6. We read the cyclic closure of $G$ clockwise from the vertex $12$. First come the
vertices $12,13,14,1,2,3$. Their edges 12-14, 13-2 and 1-3 join the first of them with the third, the second with the fifth, and
the fourth with the sixth, so they form a copy of $\Gamma_3$. Then come the vertices $4$ to $9$ with the edges 4-6, 5-8, 7-9,
another copy of $\Gamma_3$, and then $10$ and $11$ with the edge 10-11. So $G$ and $\Gamma_3\Gamma_3m$ have the same cyclic
closure. Each of the two blocks $\Gamma_3$ is contained in the other one, and $m$ is contained in $\Gamma_3$. By
Theorem~\ref{thm:blocks} we have $\satc(n,G)\ge n/2$ for all $n\ge3$.

In the linear order the graph $\Gamma_3\Gamma_3m$ has a linear saturation function, too, because it falls into parts side by
side \cite[Theorem 6]{BK}. The matching $G$ is another rotation of it: the circle is cut open in the middle of one of the blocks
$\Gamma_3$, and the edge 2-13 passes over all other blocks.

\section{Linear orders: a graph with one isolated vertex}\label{sec:linear}

The following lemma is \cite[Lemma 13]{BK} for matchings. We give a proof, because we need an explicit bound for all $n$. In
\cite{BK} a graph like $H_0$ is called a witness for $G$.

\begin{lemma}\label{lem:witness}
Let $G$ be a matching whose vertices are ordered linearly or cyclically, and let $H_0$ be a graph with $N\ge2$ vertices and an
order of the same kind. Suppose that $u$ is an isolated vertex of $H_0$, that $H_0$ does not contain $G$, and that $H_0+ux$
contains $G$ for every vertex $x\ne u$. Then for every $n\ge N$ there is a graph with $n$ vertices and at most $\binom{N-1}2$
edges that saturates $G$.
\end{lemma}

\begin{proof}
We replace $u$ by a set $I$ of $n-N+1$ isolated vertices that follow one another in the order. Let $H_1$ be the new graph. Every
vertex of $G$ has degree one, so a copy of $G$ in $H_1$ would have no vertex in $I$. Hence $H_1$ does not contain $G$. If
$v\in I$ and $x\notin I$, then $H_1+vx$ contains $G$, because $H_0+ux$ does. Now let $v$ and $v'$ be two vertices in $I$. Let
$x$ be a vertex next to $u$ in the order of $H_0$. A copy of $G$ in $H_0+ux$ contains the edge $ux$, and its other edges do not
meet $u$ and $x$. No vertex lies between $u$ and $x$. So we get a copy of $G$ in $H_1+vv'$ if we put $v$ and $v'$ in the place
of $u$ and $x$, in the right order. Finally, we add edges between vertices outside of $I$, one after the other, as long as no
copy of $G$ arises. The result saturates $G$, and all its edges join two of the $N-1$ vertices outside of $I$.
\end{proof}

\subsection*{What a copy of $G$ looks like}

Two edges $ab$ and $cd$ of an ordered graph \emph{cross} if $a<c<b<d$ or $c<a<d<b$. Edges with a common end do not cross. Let
$D=\Gamma_3m$, the matching 1-3, 2-5, 4-6, 7-8. The matching $G$ of Theorem~\ref{thm:main} consists of the edges 1-3, 2-13 and
12-14, each of which crosses the next one, and of a copy of $D$ on the vertices $4,\dots,11$. So an ordered graph contains $G$
if and only if it has edges $e_1,e_2,e_3$ with the following two properties.
\begin{enumerate}
\item[(i)] The left ends of $e_1,e_2,e_3$ follow in this order, $e_1$ crosses $e_2$, $e_2$ crosses $e_3$, and $e_1$ ends to the
left of the point where $e_3$ begins.
\item[(ii)] There is a copy of $D$ whose vertices all lie strictly between the right end of $e_1$ and the left end of $e_3$.
\end{enumerate}

\subsection*{The graph $H_0$}

Let $H_0$ be the ordered graph with the vertices $1,2,\dots,31$ and the following $16$ edges, see Figure~\ref{fig:H}.
\begin{center}
$a_1=\text{1-4}$,\quad $a_2=\text{2-18}$;\qquad $b_2=\text{16-30}$,\quad $b_3=\text{29-31}$;\qquad
$s_1=\text{3-7}$,\quad $s_2=\text{5-20}$,\quad $s_3=\text{19-21}$;\\[2pt]
$c_1=\text{6-9}$,\quad $c_2=\text{8-11}$,\quad $c_3=\text{10-13}$,\quad $c_4=\text{12-15}$,\quad $c_5=\text{14-16}$;\\[2pt]
$d_1=\text{18-23}$,\quad $d_2=\text{22-25}$,\quad $d_3=\text{24-26}$,\quad $d_4=\text{27-28}$.
\end{center}
The vertex $u=17$ is isolated. Its neighbors in the order have degree two: $16$ is an end of $c_5$ and of $b_2$, and $18$ is an
end of $a_2$ and of $d_1$. All other vertices have degree one.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.5cm,y=1cm]
\renewcommand{\hf}{0.17}
\arch{1}{4}{}
\arch{2}{18}{$a_2$}
\arch{16}{30}{$b_2$}
\arch{29}{31}{}
\arch[dashed]{3}{7}{}
\arch[dashed]{5}{20}{}
\arch[dashed]{19}{21}{}
\arch{6}{9}{$c_1$}
\arch{8}{11}{$c_2$}
\arch{10}{13}{$c_3$}
\arch{12}{15}{$c_4$}
\arch{14}{16}{}
\arch{18}{23}{$d_1$}
\arch{22}{25}{$d_2$}
\arch{24}{26}{}
\arch{27}{28}{$d_4$}
\node at (2.9,0.59) {\scriptsize $a_1$};
\node at (3.85,0.66) {\scriptsize $s_1$};
\node at (17.5,1.76) {\scriptsize $s_2$};
\node at (20.75,0.41) {\scriptsize $s_3$};
\node at (15.5,0.41) {\scriptsize $c_5$};
\node at (25.55,0.41) {\scriptsize $d_3$};
\node at (30.6,0.41) {\scriptsize $b_3$};
\foreach \i in {1,...,31} {\fill (\i,0) circle[radius=1.3pt]; \node[below,inner sep=3.5pt] at (\i,0) {\tiny \i};}
\filldraw[fill=white] (17,0) circle[radius=1.8pt];
\node at (17,-0.5) {\scriptsize $u$};
\begin{scope}[shift={(0,-1.95)}]
\renewcommand{\hf}{0.09}
\arch[very thick]{9}{17}{$e_1$}
\arch{16}{30}{$e_2$}
\arch{29}{31}{}
\arch{18}{23}{}
\arch{22}{25}{}
\arch{24}{26}{}
\arch{27}{28}{}
\node at (30.6,0.32) {\scriptsize $e_3$};
\foreach \i in {1,...,31} \fill (\i,0) circle[radius=0.9pt];
\node[right] at (0.5,0.6) {\scriptsize new edge $x$-17, $x\le15$};
\end{scope}
\begin{scope}[shift={(0,-3.6)}]
\renewcommand{\hf}{0.09}
\arch{1}{4}{}
\arch{2}{18}{$e_2$}
\arch[very thick]{17}{25}{$e_3$}
\arch{6}{9}{}
\arch{8}{11}{}
\arch{10}{13}{}
\arch{14}{16}{}
\node at (3.2,0.39) {\scriptsize $e_1$};
\foreach \i in {1,...,31} \fill (\i,0) circle[radius=0.9pt];
\node[right] at (24.8,0.6) {\scriptsize new edge 17-$x$, $x\ge19$};
\end{scope}
\begin{scope}[shift={(0,-5.2)}]
\renewcommand{\hf}{0.09}
\arch[dashed]{3}{7}{}
\arch[dashed]{5}{20}{$e_2$}
\arch[dashed]{19}{21}{}
\arch{8}{11}{}
\arch{10}{13}{}
\arch{12}{15}{}
\arch[very thick]{16}{17}{}
\node at (3.9,0.45) {\scriptsize $e_1$};
\node at (20.8,0.32) {\scriptsize $e_3$};
\foreach \i in {1,...,31} \fill (\i,0) circle[radius=0.9pt];
\node[right] at (21.8,0.6) {\scriptsize new edge 16-17 (or 17-18)};
\end{scope}
\end{tikzpicture}
\caption{The graph $H_0$, and below it copies of $G$ that arise from a new edge (very thick) at $u=17$. Two arches cross in
the picture if and only if the edges cross.}
\label{fig:H}
\end{figure}

The idea is as follows. The edges $d_1,d_2,d_3,d_4$ form a copy of $D$. Together with $b_2$ and $b_3$ they are a copy of $G$
without its first edge $e_1$, and the missing edge may join $u$ to any vertex on the left except $16$. The edges
$c_1,c_2,c_3,c_5$ form a copy of $D$ as well. Together with $a_1$ and $a_2$ they are a copy of $G$ without its edge $e_3$, and
the missing edge may join $u$ to any vertex on the right except $18$. The edges $s_1,s_2,s_3$ take care of the two vertices next
to $u$. The three parts together must not contain $G$. For this reason the second copy of $D$ is hidden in the chain
$c_1,\dots,c_5$, in which every edge crosses the next one and there are no other crossings. The chain does not contain $D$ any more
as soon as $c_1$ or $c_5$ is missing.

\subsection*{Every new edge at $u$ creates a copy of $G$}

Table~\ref{tab:copies} gives a copy of $G$ in $H_0+ux$ for each of the $30$ vertices $x\ne u$. The last column shows that the
ends of $e_1,e_2,e_3$ and the vertices of $D$ (in brackets) come in the right order. The four edges in the column $D$ form a copy
of $D$, as one sees from the order of their ends:
\begin{align*}
&d_1,d_2,d_3,d_4: & &18<22<23<24<25<26<27<28,\\
&c_1,c_2,c_3,c_5: & &6<8<9<10<11<13<14<16,\\
&c_2,c_3,c_4\text{ and the new edge}: & &8<10<11<12<13<15<16<17\ \text{ or }\ 15<17<18\text{ at the end}.
\end{align*}

\begin{table}[ht]
\centering
\begin{tabular}{llllll}
\toprule
new edge & $e_1$ & $e_2$ & $e_3$ & $D$ & order\\
\midrule
$x$-17, $x\le15$ & $x$-17 & $b_2$ & $b_3$ & $d_1,d_2,d_3,d_4$ & $x<16<17<[18,\dots,28]<29<30<31$\\
16-17 & $s_1$ & $s_2$ & $s_3$ & $c_2,c_3,c_4$, 16-17 & $3<5<7<[8,\dots,17]<19<20<21$\\
17-18 & $s_1$ & $s_2$ & $s_3$ & $c_2,c_3,c_4$, 17-18 & $3<5<7<[8,\dots,18]<19<20<21$\\
17-$x$, $x\ge19$ & $a_1$ & $a_2$ & 17-$x$ & $c_1,c_2,c_3,c_5$ & $1<2<4<[6,\dots,16]<17<18<x$\\
\bottomrule
\end{tabular}
\medskip
\caption{A copy of $G$ in $H_0+ux$ for every $x\ne u$.}
\label{tab:copies}
\end{table}

\subsection*{The graph $H_0$ does not contain $G$}

We first list the crossing pairs of edges. An edge that crosses $ab$ and begins to the right of $a$ has to begin between $a$ and
$b$ and to end to the right of $b$. We go through the $16$ edges and find the following $16$ pairs. The edge before the colon
begins first.
\begin{center}
$a_1$: $a_2$, $s_1$;\qquad $a_2$: $s_2$, $b_2$;\qquad $s_1$: $s_2$, $c_1$;\qquad $s_2$: $b_2$, $d_1$, $s_3$;\\[2pt]
$b_2$: $b_3$;\qquad $c_i$: $c_{i+1}$ for $1\le i\le4$;\qquad $d_1$: $d_2$;\qquad $d_2$: $d_3$.
\end{center}
Suppose that $H_0$ contains $G$, and let $e_1,e_2,e_3$ be edges with the properties (i) and (ii). Then $e_2$ has to appear in this
list after a colon and before a colon, so it is one of the edges $a_2,s_1,s_2,b_2,c_1,c_2,c_3,c_4,d_1,d_2$. This leads to the
triples in Table~\ref{tab:triples}. For $e_2=s_2$ the list also gives $a_2,s_2,b_2$ and $a_2,s_2,d_1$, but $a_2$ ends at $18$, while
$b_2$ and $d_1$ begin at $16$ and $18$. So these two triples do not satisfy (i).

\begin{table}[ht]
\centering
\begin{tabular}{lllll@{\qquad\qquad}llll}
\toprule
$e_1$ & $e_2$ & $e_3$ & between & edges there & $e_1$ & $e_2$ & $e_3$ & between\\
\midrule
$a_1$ & $a_2$ & $b_2$ & $5,\dots,15$ & $c_1,c_2,c_3,c_4$ & $a_1$ & $a_2$ & $s_2$ & none\\
$s_1$ & $s_2$ & $b_2$ & $8,\dots,15$ & $c_2,c_3,c_4$ & $a_1$ & $s_1$ & $s_2$ & none\\
$s_1$ & $s_2$ & $d_1$ & $8,\dots,17$ & $c_2,c_3,c_4,c_5$ & $a_1$ & $s_1$ & $c_1$ & $5$\\
$s_1$ & $s_2$ & $s_3$ & $8,\dots,18$ & $c_2,c_3,c_4,c_5$ & $a_2$ & $s_2$ & $s_3$ & none\\
$a_2$ & $b_2$ & $b_3$ & $19,\dots,28$ & $s_3,d_2,d_3,d_4$ & $s_1$ & $c_1$ & $c_2$ & none\\
$s_2$ & $b_2$ & $b_3$ & $21,\dots,28$ & $d_2,d_3,d_4$ & $c_{i-1}$ & $c_i$ & $c_{i+1}$ & none\\
& & & & & $s_2$ & $d_1$ & $d_2$ & $21$\\
& & & & & $d_1$ & $d_2$ & $d_3$ & none\\
\bottomrule
\end{tabular}
\medskip
\caption{All triples of edges of $H_0$ with property (i), where $2\le i\le4$, the vertices strictly between the right end of $e_1$
and the left end of $e_3$, and the edges of $H_0$ that have both ends there. On the right there are no such edges.}
\label{tab:triples}
\end{table}

By (ii) the edges in one of the lines on the left contain a copy of $D$. Since $D$ has four edges, there have to be four edges in
this line, and they have to be the copy of $D$. But $D$ has two crossing pairs, and the edge 7-8 of $D$ does not cross any other
edge. In $c_1,c_2,c_3,c_4$ and in $c_2,c_3,c_4,c_5$ every edge crosses another one, and in $s_3,d_2,d_3,d_4$ only one pair of edges
crosses. This is a contradiction. Hence $H_0$ does not contain $G$.

Now Lemma~\ref{lem:witness} with $N=31$ shows that $\satl(n,G)\le\binom{30}2=435$ for all $n\ge31$. This completes the proof of
Theorem~\ref{thm:main}.\qed

\section{Infinitely many examples}\label{sec:family}

We prove Theorem~\ref{thm:family}. Let $k\ge1$, and let $D_k=\Gamma_3m\cdots m$ with $k$ blocks $m$, so that $D_1=D$. The matching
$G_k$ consists of three edges as in (i) and of a copy of $D_k$ as in (ii). Its cyclic closure is also the cyclic closure of
$\Gamma_3\Gamma_3m\cdots m$ with $k$ blocks $m$, and Theorem~\ref{thm:blocks} gives $\satc(n,G_k)\ge n/2$ for all $n\ge3$.

For the linear order we make the chain and the block $d_1,\dots,d_4$ in $H_0$ longer. The new graph has the edges $a_1$, $a_2$,
$b_2$, $b_3$, $s_1$, $s_2$, $s_3$, a chain $c_1,\dots,c_p$ with $p=2k+3$, and $d_1,\dots,d_{k+3}$. We describe it by the order of the
ends of its edges from left to right:
\begin{gather*}
a_1,\ a_2,\ s_1,\ a_1,\ s_2,\quad c_1,\ s_1,\ c_2,\ c_1,\ c_3,\ c_2,\ c_4,\ c_3,\ \dots,\ c_p,\ c_{p-1},\ c_p,\quad u,\\
d_1,\ s_3,\ s_2,\ s_3,\ d_2,\ d_1,\ d_3,\ d_2,\ d_3,\ d_4,\ d_4,\ \dots,\ d_{k+3},\ d_{k+3},\quad b_3,\ b_2,\ b_3 .
\end{gather*}
Here every name stands for one end of this edge, and $u$ is the isolated vertex. The vertex directly before $u$ is also the left
end of $b_2$, and the vertex directly after $u$ is also the right end of $a_2$. We get a graph with $25+6k$ vertices and $13+3k$
edges. For $k=1$ it is the graph of Section~\ref{sec:linear}, and we call it $H_0$ again.

\emph{Every new edge at $u$ creates a copy of $G_k$.} We use Table~\ref{tab:copies} with the same edges $e_1,e_2,e_3$. In the column
$D$ we now take the following copies of $D_k$. If $x$ is on the left of $u$ and not next to it, we take $d_1,\dots,d_{k+3}$. If $x$
is on the right of $u$ and not next to it, we take $c_1,c_2$ and $c_3,c_5,\dots,c_{2k+3}$. If $x$ is next to $u$, we take $c_2,c_3$
and $c_4,c_6,\dots,c_{2k+2}$ and the new edge.

\emph{The graph $H_0$ does not contain $G_k$.} The crossing pairs are the same as before, except that now $c_i$ crosses $c_{i+1}$ for
$1\le i\le2k+2$. So the triples $e_1,e_2,e_3$ are those of Table~\ref{tab:triples}, now with $2\le i\le2k+2$, and in the six lines on
the left we have the edges
\begin{gather*}
c_1,\dots,c_{2k+2};\qquad c_2,\dots,c_{2k+2};\qquad c_2,\dots,c_{2k+3};\qquad c_2,\dots,c_{2k+3};\\
s_3,d_2,\dots,d_{k+3};\qquad d_2,\dots,d_{k+3} .
\end{gather*}
In the last two cases there is only one crossing pair, but $D_k$ has two. So a copy of $D_k$ would have to be a part of the chain.
Three edges of the chain that form a copy of $\Gamma_3$ are $c_i,c_{i+1},c_{i+2}$ for some $i$. The other $k$ edges of the copy
lie to the right of them, and they cross neither $c_{i+2}$ nor each other. So they are among $c_{i+4},c_{i+5},\dots$, and no two of
them follow each other in the chain. The last of them is $c_j$ with $j\ge i+4+2(k-1)\ge2k+3$. Since the chain ends with
$c_{2k+3}$, we have $j=2k+3$ and $i=1$. Hence the copy contains $c_1$ and $c_{2k+3}$. But none of the sets above contains both.
So $H_0$ does not contain $G_k$, and Lemma~\ref{lem:witness} with $N=25+6k$ completes the proof of Theorem~\ref{thm:family}.\qed

\section{Programs}\label{sec:programs}

Two short Python programs and a file with the graphs accompany this paper as ancillary files. The programs share no code, and the
proofs do not use them. The program \file{verify.py} tests the definitions directly, by putting the vertices of one graph on
vertices of the other from left to right. It checks the graph $H_0$ for $k=1,2,3$, all lines of the two tables, and
Theorem~\ref{thm:blocks} for small blocks and small $n$. The program \file{second\_check.py} goes through all sets of seven edges
of $H_0$ and uses other methods for the rest. Both also check a graph with $31$ vertices and $275$ edges that arises from $H_0$ by
adding edges and saturates $G$. So the bound $435$ in Theorem~\ref{thm:main} is not sharp.

\section{Open questions}\label{sec:open}

The smallest example here has seven edges. We do not know an ordered graph $G$ with fewer edges for which $\satl(n,G)$ is bounded and
$\satc(n,G)$ is linear. It also remains open which matchings have a bounded saturation function, in either order. Bo\v skovi\'c and
Keszegh do not know an algorithm that decides this for a given graph \cite[Section 5]{BK}.

In the example of \cite{Note} the matching 1-2, 3-4, 5-6, 7-8 has a linear saturation function already on its own
\cite[Theorem 6]{BK}. Are there two ordered graphs $A$ and $B$ such that $\satl(n,A)$ and $\satl(n,B)$ are bounded, but the
saturation function of the pair is linear?

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full
responsibility for the contents.


\begin{thebibliography}{9}
\raggedright

\bibitem{BK}
V. Bo\v skovi\'c and B. Keszegh, Saturation of ordered graphs, \emph{SIAM J. Discrete Math.} \textbf{37} (2023), 1118-1141.
\href{https://doi.org/10.1137/22M1485735}{doi:10.1137/22M1485735}. The numbers of statements refer to
\href{https://arxiv.org/abs/2203.05307v1}{arXiv:2203.05307v1}.

\bibitem{BK26}
V. Bo\v skovi\'c and B. Keszegh, Saturation and semisaturation of oriented graphs, preprint, 2026.
\href{https://arxiv.org/abs/2610.18600v1}{arXiv:2610.18600v1}.

\bibitem{Circle}
12fn (name on GitHub, work directed by F. Norris), When every new chord completes the pattern: small saturated hosts on a
circle, notes in the repository \file{open-math-progress}, commit \file{60f662419e}, 22 December 2026.
\url{https://github.com/12fn/open-math-progress/tree/main/research/cyclic-ordered-saturation}.

\bibitem{KT}
L. K\'aszonyi and Zs. Tuza, Saturated graphs with minimal number of edges, \emph{J. Graph Theory} \textbf{10} (1986), 203-210.
\href{https://doi.org/10.1002/jgt.3190100209}{doi:10.1002/jgt.3190100209}.

\bibitem{Note}
ElonSG (name on GitHub), Preregister an ordered matching refutation of Bo\v skovi\'c-Keszegh Problem 43, issue 45595 in the
repository the-omega-institute/trureturing, 18 December 2026.
\url{https://github.com/the-omega-institute/trureturing/issues/45595}.

\bibitem{OS}
J. O'Neill and S. Spiro, Saturation problems in convex geometric hypergraphs, \emph{European J. Combin.} \textbf{110} (2023),
103702. \href{https://arxiv.org/abs/2109.09931}{arXiv:2109.09931}.

\end{thebibliography}
\end{document}